\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=30mm,top=27mm,bottom=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Connectivity partitions with and without prescribed vertices},
  pdfkeywords={Graph partition, vertex connectivity, minimum degree, prescribed vertices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Bin}{\operatorname{Bin}}

\title{Connectivity partitions with and without prescribed vertices}
\author{Rui Li$^{1,}$\footnote{Email:lirui@hhu.edu.cn} \; Baogang  Xu$^{2,}$\footnote{Email: baogxu@njnu.edu.cn OR baogxu@hotmail.com. Supported by 2024YFA1013902.}\\
	\small $^{1}$School of Mathematics, Hohai University, Nanjing, China\\
	\small $^{2}$ School of Mathematical Sciences, Nanjing Normal University, Nanjing, 210023,  China }
\date{\vspace{-1em}}

\begin{document}

\iffalse
\begin{center}
{\LARGE\bfseries\paperTitle\par}
\medskip
{ Rui Li$^{1,}$\footnote{Email:lirui@hhu.edu.cn}  \qquad Baogang Xu$^{2,}$\footnote{Email: baogxu@njnu.edu.cn OR baogxu@hotmail.com. Supported by 2024YFA1013902.}}
\smallskip
{\small

$^{2}$Institute of Mathematics, School of Mathematical Sciences,\par
Nanjing Normal University, Nanjing, China\par
\smallskip
\href{mailto:lirui@hhu.edu.cn}{\texttt{lirui@hhu.edu.cn}}\qquad
\href{mailto:baogxu@njnu.edu.cn}{\texttt{baogxu@njnu.edu.cn}}\par}
\end{center}
\fi

\maketitle

\begin{abstract}
Thomassen conjectured in 1983 that for every $k$, there exists an $f(k)$ such that for every graph $G$ with $\kappa(G)\ge f(k)$ and every subset $X\subseteq V(G)$ with $|X|\le k$, $G$ admits a bipartition $S$ and $T$ such that $X\subseteq S$, $\kappa(G[S])\ge k$, $\kappa(G[T])\ge k$, and every vertex of $S$ has at least $k$ neighbors in $T$. We disprove this conjecture by showing that, for every $k\ge3$, a single preassigned vertex in the first part can prevent such a partition even in bipartite graphs of arbitrarily high connectivity. We also show that if no vertex is prescribed in the first part, $\kappa(G)\ge 3k-2$ and $\delta(G)\ge \lceil35k/4\rceil$ suffice to guarantee such a bipartition. This improves the earlier results of Zhou, Yan and Gao (2026) and K\"uhn and Osthus (2003).
\end{abstract}

\section{Introduction}

All graphs are finite, simple and nonempty. For $U\subseteq V(G)$, let $G[U]$ be the subgraph of $G$ induced by $U$, write $d_U(v)=|N_G(v)\cap U|$ and $e(U)=|E(G[U])|$. A graph is $k$-connected if it has more than $k$ vertices and remains connected after deletion of fewer than $k$ vertices.
The {\em connectivity} $\kappa(G)$ of $G$ is the largest integer $k$ such that $G$ is $k$-connected, with $\kappa(G)=0$ if $G$ is disconnected or has only one vertex. We use $\delta(G)$ to denote the minimum degree of $G$.  Throughout, $k$ is a positive integer and a partition has two nonempty parts unless specified otherwise.

Thomassen \cite{ThD} proved that for any $k$, every graph with sufficiently high connectivity admits a partition into two $k$-connected induced subgraphs, and one can put a given vertex in the first part simply by interchanging the two parts. Is this still possible if each vertex of the first part must have at least $k$ neighbours in the second?
K\"uhn and Osthus \cite[Theorem~2]{KO} generalized the above conclusion of Thomassen \cite{ThD} and proved that every graph $G$ with sufficiently high connectivity has a partition $V(G)=S\mathbin{\dot\cup}T$ satisfying
\begin{equation}\label{conpart}
  \kappa(G[S])\ge k,\qquad \kappa(G[T])\ge k,\qquad
  d_T(v)\ge k\quad\text{for every }v\in S.
\end{equation}
K\"uhn and Osthus \cite[p.~31]{KO} also attributed the following conjecture to Thomassen \cite{Th}.

\begin{conjecture}[Thomassen]
For every $k$ there is an integer $f(k)$ such that, whenever $G$ is $f(k)$-connected and $X\subseteq V(G)$ has size at most $k$, there is a partition satisfying \eqref{conpart} with $X\subseteq S$.
\end{conjecture}

We disprove this conjecture by constructing, for any $D\ge3$, a $D$-connected bipartite graph $G$ with a prescribed vertex $x$ such that, for any bipartition $S$ and $T$ of $V(G)$ with $x\in S$ and $\delta(G[S])\ge3$, some vertex of $G$ has all its neighbors in $S$.

\begin{theorem}\label{negative}
For every integer $D\ge3$ there is a $D$-connected bipartite graph $G$ with a vertex $x$ such that, for every nonempty $S\subseteq V(G)$,
\[
 x\in S\quad\text{and}\quad\delta(G[S])\ge3
 \quad\Longrightarrow\quad N_G(z)\subseteq S\quad\text{for some }z\in V(G).
\]
\end{theorem}

\iffalse For any fixed $k\ge3$, we can take $D$ arbitrarily large. Theorem~\ref{negative} then disproves the conjecture with $X=\{x\}$. Taking $D\ge k$ and enlarging $\{x\}$ to a $k$-set also disproves the formulation with exactly $k$ prescribed vertices in Kim, K\"uhn and Osthus \cite[Conjecture~1.3]{KKO}.\fi

\medskip
\noindent\textbf{Choosing both parts freely.}
K\"uhn and Osthus \cite{KO} gave a quadratic connectivity bound for \eqref{conpart} and asked whether a linear bound suffices. Zhou, Yan and Gao \cite[Theorem~1.5]{ZYG} answered this question by proving that $641k$-connectivity suffices. We obtain a smaller bound by separating the roles of connectivity and minimum degree.

\begin{theorem}\label{main}
Let $G$ be a graph with $\kappa(G)\ge3k-2$. If $\delta(G)\ge\lceil35k/4\rceil$, then $G$ has a partition satisfying \eqref{conpart}. For every $\varepsilon>0$, the same conclusion holds under the minimum degree assumption $\delta(G)\ge(4+\sqrt{21}+\varepsilon)k$ for all sufficiently large $k$.
\end{theorem}

Since $\delta(G)\ge\kappa(G)$, $\lceil35k/4\rceil$-connectivity suffices for every $k$. A lower bound is $2k+1$ as evidenced by $K_{2k+1}$, since $\kappa(K_{2k+1})=2k$ and any two disjoint $k$-connected subgraphs require at least $2k+2$ vertices.

\medskip
\noindent\textbf{Minimum degree.}
If both induced subgraphs in \eqref{conpart} need only have minimum degree at least $k$, the requirements become
\begin{equation}\label{degpart}
 \delta(G[S])\ge k,\qquad d_T(v)\ge k\quad\text{for every }v\in V(G).
\end{equation}

K\"uhn and Osthus \cite[Theorem~1]{KO} gave a quadratic minimum degree bound. Ma and Wu \cite{MW} proved a linear bound (their proof of Theorem~2 gives $50k$ for all sufficiently large $k$). We show that minimum degree $5k+1$ suffices for a bipartition satisfying (\ref{degpart}).

\begin{theorem}\label{mind}
If $\delta(G)\ge5k+1$, then $G$ has a partition satisfying \eqref{degpart}. For every $\varepsilon>0$, minimum degree at least $(2+\sqrt5+\varepsilon)k$ suffices for sufficiently large $k$.
\end{theorem}

\medskip
\noindent\textbf{The idea of the proofs.}
In Section~\ref{sec:root} we use a rooted tree to force many of its leaves into the part containing the root. These leaves contain the neighbourhood of a vertex added below the tree.

For the two positive results we choose $S$ last. We first find a set $B$ to be included in $T$ and a set $A=V(G)\setminus B$ spanning many edges. We then enlarge $B$ until every vertex has at least $k$ neighbours in it. The difficulty is to leave enough edges in $A$ to find $S$ there.

For comparison, we write $k$ for the target connectivity in Zhou, Yan and Gao \cite[Lemma~3.1]{ZYG}. They start with a part of average degree at least $16k$ in which each subgraph has average degree at most $512k$. The resulting order has at most $512k$ later neighbours per vertex. For each vertex needing more neighbours across the cut, they list $128k$ earlier neighbours. They then use Moser--Tardos resampling to meet all the list requirements.

We retain the idea of adding vertices in order. For the bound $D=\lceil35k/4\rceil$, we maximize $|B|$ subject to leaving a dense set outside $B$. By counting the degree of each vertex up to $r=\lfloor(D-k)/2\rfloor$, we obtain both a lower bound on the number of edges in $A$ and an order of $A$ with at most $r$ later neighbours per vertex (Lemma~\ref{prep}). By allowing both earlier neighbours and neighbours already in $B$, we can take lists of length $m=D-r$. Each vertex of $A$ appears on at most $r$ lists.

We mark vertices independently. On each list with $i<k$ marks, we choose $k-i$ entries uniformly from the unmarked entries. Lemma~\ref{list} bounds the expected number of edges lost from $A$ in these two steps. The order ensures that every vertex moved to $B$ has at least $k$ neighbours there when it is added (Lemma~\ref{order}). In Sections~\ref{sec:connect} and \ref{sec:degree}, we combine these steps to complete the proofs. For the minimum degree condition an orientation replaces the order.

\section{The obstruction at a prescribed vertex}\label{sec:root}

For $k\ge3$, we construct a bipartite graph that admits no bipartition which satisfies \eqref{conpart} and has a prescribed single vertex in the first part.

\begin{proof}[Proof of Theorem~\ref{negative}]
Take $h=\max\{2,1+\lceil\log_2(D/3)\rceil\}$, so that $3\cdot2^{h-1}\ge D$. Start with a complete rooted $D$-ary tree of height $h$, with root $x$ and leaf set $L$. For each $D$-element subset $A$ of $L$, add a vertex $z_A$ with neighbourhood exactly $A$, and let $Z$ be the set of newly added vertices. Thus the last two levels form the incidence graph used by K\"uhn and Osthus \cite[Proposition~6]{KO}. Let the resulting bipartite graph be $G$. Counting the tree vertices and then the added vertices gives
\[
                  |V(G)|=\frac{D^{h+1}-1}{D-1}+\binom{D^h}{D}.
\]
For example, $D=3$ gives $h=2$ and a graph on $13+84=97$ vertices.

Let $R$ be a subset of $V(G)$ with $|R|<D$, and write $G'=G-R$. Since any two distinct vertices in $L$ have
\[
                         \binom{D^h-2}{D-2}\ge D
\]
common neighbours in $Z$, all vertices of $L\setminus R$ lie in one component of $G'$. Every surviving vertex in $Z$ has a neighbour in $L\setminus R$, and every surviving internal vertex has a surviving child. By following such children we reach $L\setminus R$. This proves that $\kappa(G)\ge D$. In fact $\kappa(G)=D$, since $d_G(x)=D$.

Now suppose that $x\in S$ and $\delta(G[S])\ge3$. Let $s_i$ count the tree vertices at level $i$ that lie in $S$. The root has at least three children in $S$. At each subsequent level below the root, an internal vertex in $S$ has at most one neighbour other than its children. Since distinct vertices have disjoint sets of children, we have
\[
 s_1\ge3,\qquad s_{i+1}\ge2s_i\quad(1\le i<h).
\]
It follows that $|L\cap S|=s_h\ge3\cdot2^{h-1}\ge D$. Choose any $D$-set $A\subseteq L\cap S$. Then $N_G(z_A)=A\subseteq S$.
\end{proof}

If $z_A\in S$, the condition across the cut fails at $z_A$. If $z_A\in T$, then $z_A$ is isolated in $G[T]$. Thus prescribing $x$ can prevent even \eqref{degpart} when $k\ge3$. Since we can take $D\ge k$ arbitrarily large and enlarge $\{x\}$ to a $k$-set, this also disproves the formulation with exactly $k$ prescribed vertices in Kim, K\"uhn and Osthus \cite[Conjecture~1.3]{KKO}.

For one prescribed vertex the remaining cases have exact connectivity thresholds $3$ and $5$ for $k=1$ and $k=2$, respectively. The complete graph example gives both lower bounds. For $k=1$, take as $S$ the ends of an edge incident with the prescribed vertex in a $3$-connected graph. The remaining graph is connected and each end has at least two neighbours in it. For $k=2$, Curran and Yu \cite{CY} proved that in a $5$-connected graph every edge lies on an induced cycle whose deletion leaves a $2$-connected graph. Choose an edge incident with the prescribed vertex and let $S$ be the vertex set of such a cycle. Each vertex of $S$ has just two neighbours on the cycle and hence at least three in $T$.

\section{Completing lists of neighbours}\label{sec:lists}

In both positive results we start with a partition $V(G)=A\mathbin{\dot\cup}B$. We shall move a set $M\subseteq A$ to $B$. We want two things from this move. Every vertex in $A$ should have at least $k$ neighbours in $B\cup M$, and the remaining set $R=A\setminus M$ should span enough edges for us to find $S$ in $R$.

Fix integers $m\ge k$ and $r\ge1$. For each $v\in A$ with $d_B(v)<k$, choose a set $Q_v$ of $m$ distinct neighbours of $v$, called its \emph{list}. We may also give lists to other vertices of $A$. Entries may belong to either $A$ or $B$. Assume that each vertex of $A$ belongs to at most $r$ lists. There is no restriction on how often a vertex of $B$ may occur. Write $X$ for the set of vertices with lists.

Mark every vertex independently with probability $p$, where $0<p<1$. For each list with $i<k$ marks, choose $k-i$ additional entries uniformly from its unmarked entries. Use the original marks for all lists and make the additional choices independently given the marks. Let $U$ be the set of unmarked vertices in $A$ and let $R$ consist of the vertices of $U$ that were never chosen. Put $M=A\setminus R$. Since each list has at least $k$ entries in $B\cup M$, we have $d_{B\cup M}(v)\ge k$ for every $v\in A$.

Write $s_+=\max\{s,0\}$ and put
\begin{equation}\label{param}
 q=1-p,\qquad L_j=\E(k-\Bin(j,p))_+,\qquad
 L=L_m,\quad J=L_{m-1},\quad h_0=\frac{rqJ}{m}.
\end{equation}
Thus $L$ is the expected number of additional choices on one list. If we know that one particular entry is unmarked, the corresponding expectation is $J$. We shall use both estimates, since the ends of an edge may occur together on several lists.

\begin{lemma}\label{list}
There are numbers $0\le b_v\le h_0$ for $v\in A$ such that $\sum_{v\in A}b_v\le |X|L$ and
\[
 \Pr(v,w\in R)\ge q^2-b_v-b_w\qquad(v,w\in A,\ v\ne w).
\]
For every $c\ge0$,
\begin{equation}\label{loss}
 \E\bigl[e(R)+c(|U|-|R|)\bigr]
 \ge q^2e(A)-\sum_{v\in A}(d_A(v)-c)b_v.
\end{equation}
In particular, if $c\le\delta(G[A])$, then
\begin{equation}\label{simpleloss}
 \E[e(R)-c|R|]\ge(q^2-2h_0)e(A)-c(q-h_0)|A|.
\end{equation}
\end{lemma}

\begin{proof}
Let $F_v$ be the event that $v$ is chosen as an additional entry at least once. Put $a_v=\Pr(F_v)$ and $b_v=\min\{a_v,h_0\}$. Counting all additional choices gives $\sum b_v\le\sum a_v\le |X|L$.

We claim that $\Pr(F_v,\ w\in U)\le b_v$ for distinct $v,w\in A$. The bound $a_v$ is clear. Consider a list containing $v$. If it does not contain $w$, the probability that $v$ is chosen on this list and $w$ is unmarked is $qL/m\le qJ/m$, by symmetry. If it contains both vertices, condition on $w$ being unmarked and on exactly $i$ marks among the other $m-1$ entries. Given this information, $v$ is unmarked with probability $(m-1-i)/(m-1)$. If it is unmarked, it is one of $m-i$ entries from which we choose $(k-i)_+$ uniformly. Thus the conditional probability of choosing $v$ is
\[
 \frac{m-1-i}{m-1}\frac{(k-i)_+}{m-i}\le\frac{(k-i)_+}{m}.
\]
Here the inequality follows from $m(m-1-i)\le(m-1)(m-i)$. Taking expectations over $i$ and multiplying by $q$ gives the same upper bound $qJ/m$. The union bound over the at most $r$ lists containing $v$ now gives $\Pr(F_v,\ w\in U)\le h_0$, proving the claim.

If $v,w$ are both unmarked but do not both belong to $R$, then at least one of $F_v,F_w$ occurs. Hence
\[
 \Pr(v,w\in R)\ge q^2-\Pr(F_v,\ w\in U)-\Pr(F_w,\ v\in U)
                 \ge q^2-b_v-b_w .
\]
Summing over the edges of $G[A]$ counts $b_v$ exactly $d_A(v)$ times. On the other hand, $|U|-|R|$ counts the distinct vertices of $A$ chosen as additional entries, so that
\[
 \E e(R)\ge q^2e(A)-\sum_{v\in A}d_A(v)b_v,\qquad
 \E(|U|-|R|)=\sum_{v\in A}a_v\ge\sum_{v\in A}b_v .
\]
This proves \eqref{loss}. If $d_A(v)\ge c$ for every $v\in A$, we may replace each $b_v$ on the right of \eqref{loss} by $h_0$. Subtracting $c\E|U|=cq|A|$ from both sides gives \eqref{simpleloss}.
\end{proof}

For connectivity we must take care when adding vertices of $M$ to $B$. If the required neighbours of a vertex are all added later, the degree guarantee alone does not justify adding that vertex. The following ordering avoids this difficulty.

\begin{lemma}\label{order}
Suppose that each $v\in A$ with $d_B(v)<k$ has a list $Q_v$ of neighbours, that $G[B]$ is $k$-connected and that $A$ is ordered so that each $Q_v$ consists of vertices in $B$ and vertices preceding $v$ in $A$. If $M\subseteq A$ satisfies $|Q_v\cap(B\cup M)|\ge k$ for every list, then $G[B\cup M]$ is $k$-connected. For any $S\subseteq A\setminus M$ inducing a $k$-connected graph, the partition $S,V(G)\setminus S$ satisfies \eqref{conpart}.
\end{lemma}

\begin{proof}
Adding a vertex with at least $k$ neighbours in a $k$-connected graph preserves $k$-connectivity. Indeed, after fewer than $k$ deletions the old graph stays connected and the new vertex, if it survives, retains a neighbour there.

Add the vertices of $M$ to $B$ in the given order. When $v$ is added, all entries of $Q_v\cap(B\cup M)$ are already present if $v$ has a list. Otherwise $v$ has at least $k$ neighbours in $B$. Thus $G[B\cup M]$ is $k$-connected. Every vertex left in $A\setminus M$ now has at least $k$ neighbours in $B\cup M$. We may therefore add all vertices of $A\setminus(M\cup S)$ in any order. The resulting graph $G[T]$ is $k$-connected, and each $v\in S$ has at least $k$ neighbours in $B\cup M\subseteq T$.
\end{proof}

\section{Finding the initial partition and the order}\label{sec:order}

For Theorem~\ref{main} we need a $k$-connected set $B$, enough edges in its complement $A$, and an order of $A$ with few later neighbours at each vertex. The last requirement serves two purposes. A vertex with few later neighbours has many neighbours available for its own list. It can also appear on few lists, since only its later neighbours may use it.

\subsection{Extending disjoint sets}

The next lemma explains the connectivity assumption $3k-2$ in Theorem~\ref{main}. We use it with three sets. We adapt the two-set argument in Krone \cite[Application on graph decomposition]{Kr}, who traces the method to Thomassen \cite{ThD} and Stiebitz \cite{St}.

\begin{lemma}\label{extend}
Let $t\ge1$ be an integer and suppose $\kappa(G)\ge t(k-1)+1$. If $D_1,\ldots,D_t$ are pairwise disjoint vertex sets inducing $k$-connected graphs, then $V(G)$ has a partition into sets $C_1,\ldots,C_t$ such that $D_i\subseteq C_i$ and $G[C_i]$ is $k$-connected for every $i$.
\end{lemma}

\begin{proof}
Choose pairwise disjoint sets $C_i\supseteq D_i$ inducing $k$-connected graphs so as to maximize $\sum_i|C_i|$. Suppose that $Y_0=V(G)\setminus\bigcup_i C_i$ is nonempty. We successively find nonempty sets
\[
                      Y_0\supseteq Y_1\supseteq\cdots\supseteq Y_t .
\]
Given $Y_{i-1}$, the graph $G[C_i\cup Y_{i-1}]$ cannot be $k$-connected, since otherwise we could enlarge $C_i$. Its order exceeds $k$, so there is a set $Z_i$ of at most $k-1$ vertices whose deletion disconnects it. All vertices of $C_i\setminus Z_i$ lie in a single component. Take $Y_i$ to be the vertex set of any other component. Then $Y_i\subseteq Y_{i-1}\setminus Z_i$.

To see what separates $Y_t$ from the rest of $G$, consider a neighbour of $Y_i$ outside $Y_i$ in $Y_0\cup C_1\cup\cdots\cup C_i$. If it lies in $C_i\cup Y_{i-1}$, it must belong to $Z_i$ by the choice of the component. Otherwise it is an outside neighbour of $Y_{i-1}$ in the preceding step. Induction puts every such neighbour in $Z_1\cup\cdots\cup Z_i$.

In particular all outside neighbours of $Y_t$ lie in $Z=\bigcup_{i=1}^t Z_i$. The set $Y_t$ misses $Z$, and $C_1\setminus Z_1$ is nonempty and misses every later $Z_i$. Thus $G-Z$ is disconnected, although $|Z|\le t(k-1)$.
\end{proof}

\subsection{A density condition stable under separation}

We first dispose of two easy cases. If $k=1$, in a connected graph of minimum degree at least three choose an edge $xy$ such that the largest component of $G-\{x,y\}$ has maximum possible order. Any other component contains an edge, since every vertex has degree at least three. The largest component has a neighbour in $\{x,y\}$ since $G$ is connected. Deleting the ends of the other edge leaves this component together with $x$ and $y$ in a larger component, a contradiction. Thus we can take $S=\{x,y\}$.

For the rest of this section let $k\ge2$, $\ell=k-1$, $\kappa(G)\ge3k-2$ and $\delta(G)\ge D$, where $D$ is an integer. Put
\[
 r=\lfloor(D-k)/2\rfloor,\qquad m=D-r,\qquad
 h=\min\{2\ell,\lfloor r/2\rfloor\}.
\]
We assume $h\ge1.85\ell$, as will be the case in our applications. If $G$ contains a $k$-connected subgraph of order at most $2\ell$, take its vertex set as $S$. Then $\kappa(G-S)\ge3k-2-2\ell=k$ and $d_T(v)\ge D-|S|+1\ge k$ for every $v\in S$. We may therefore assume that no such subgraph exists.

Call a set $W$ \emph{dense} if
\begin{equation}\label{density}
  |W|\ge h,\qquad H(W):=\sum_{v\in W}\min\{d_W(v),r\}\ge r(|W|-\ell).
\end{equation}
Every nonempty vertex set inducing minimum degree at least $r$ is dense. The reason for subtracting $\ell$ is that the two sides of a separation of order at most $\ell$ count at most $\ell$ vertices twice.

\begin{lemma}\label{dense}
An inclusion-minimal dense set $W$ has at least $2k-1$ vertices and induces a $k$-connected graph.
\end{lemma}

\begin{proof}
First suppose $|W|=h$. As long as the current order $j$ exceeds $\ell+1$, there is a set of at most $\ell$ vertices whose deletion disconnects the current graph, since $j\le2\ell$. If the cut has size $z\le\ell$, a smallest component has at most $(j-z)/2$ vertices. A vertex in this component has degree at most $z+(j-z)/2-1\le(j+\ell-2)/2$ in the current graph. Remove just this vertex and repeat. We obtain
\[
 e(W)\le\binom{\ell+1}2+\sum_{j=\ell+2}^h\frac{j+\ell-2}{2}
 \le\frac{h^2+2h\ell-\ell^2}{4}<h(h-\ell)\le\frac r2(h-\ell).
\]
The strict inequality follows from $3(h/\ell)^2-6h/\ell+1>0$, since $h/\ell\ge1.85$. Hence $H(W)\le2e(W)<r(h-\ell)$ and no set of order $h$ is dense.

Now let $W$ be minimal dense. Since $|W|>h$, for every $v\in W$ the set $W\setminus\{v\}$ satisfies the order requirement in \eqref{density} and must fail its second inequality. Deleting $v$ removes a term of at most $d_W(v)$ from $H(W)$ and decreases the term of each neighbour by at most one. It follows that
\[
 2d_W(v)\ge H(W)-H(W\setminus\{v\})>r .
\]
Suppose $W=W_1\cup W_2$ with $Z=W_1\cap W_2$ of size at most $\ell$, both differences nonempty, and no edge joining the two differences. A vertex in $W_i\setminus Z$ has all its neighbours in $G[W]$ on side $W_i$. Hence $|W_i|>r/2\ge h$. By subadditivity of $t\mapsto\min\{t,r\}$ and minimality,
\[
 H(W)\le H(W_1)+H(W_2)<r(|W|+|Z|-2\ell)\le r(|W|-\ell),
\]
a contradiction. Thus $G[W]$ is $k$-connected, and our assumption excluding small $k$-connected subgraphs gives $|W|\ge2k-1$.
\end{proof}

\subsection{Maximizing the second part}

We use the following special case of Stiebitz's theorem \cite{St}. Every graph of minimum degree at least $2r+1$ has a partition into two nonempty sets each inducing a graph of minimum degree at least $r$.

\begin{lemma}\label{prep}
With the above notation and assumptions, there is a partition $V(G)=A\mathbin{\dot\cup}B$ such that $G[B]$ is $k$-connected, $A$ contains a dense set, and $A$ has an order in which each vertex has at most $r$ later neighbours. Moreover, writing $N=|A|$ and $X=\{v\in A:d_B(v)<k\}$, we have
\begin{equation}\label{excess}
 \begin{aligned}
 E_*&:=\sum_{v\in A}(d_A(v)-r)_+\ge(m-\ell)|X|,\\
 2e(A)&\ge r(N-\ell)+E_* .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Every induced subgraph of $G$ of minimum degree at least $2r+1$ contains two disjoint dense sets inducing $k$-connected graphs. To see this, apply Stiebitz's theorem. Each part is dense, so we may take a minimal dense subset in each part and apply Lemma~\ref{dense}.

Choose $B$ of maximum cardinality subject to
\[
 |B|\ge2k-1,\qquad G[B]\text{ is $k$-connected},\qquad
 A=V(G)\setminus B\text{ contains a dense set}.
\]
Since $D\ge2r+k$, the preceding observation and Lemma~\ref{dense} guarantee that such a choice exists.

\smallskip
\noindent\emph{Claim.} Some $u\in A$ satisfies $d_B(u)\ge k$.

Suppose to the contrary that every vertex in $A$ has at most $k-1$ neighbours in $B$. Then $\delta(G[A])\ge2r+1$, so $A$ contains two disjoint dense sets inducing $k$-connected graphs. Apply Lemma~\ref{extend} to these sets and $B$. The required connectivity is $3(k-1)+1=3k-2$. In the resulting partition the part containing $B$ equals $B$, since either of the two dense sets would still be available outside an enlarged part. We have therefore partitioned $A$ into two sets $A_1,A_2$ inducing $k$-connected graphs, each containing a dense set.

Consider the bipartite graph of edges between $A$ and $B$. Both sides have at least $2k-1$ vertices. A vertex cover of size at most $2k-2$ would leave a vertex on each side and destroy all edges between them, contradicting $\kappa(G)\ge3k-2$. By K\H{o}nig's theorem there is a matching of size $2k-1$. At least $k$ of these edges join $B$ to the same $A_i$. Fewer than $k$ vertex deletions leave both $G[B]$ and $G[A_i]$ connected and at least one matching edge intact. Hence $G[B\cup A_i]$ is $k$-connected. The other part still contains a dense set, contrary to the choice of $B$. This proves the claim.

\smallskip
\noindent\emph{Constructing the order.}
Adding $u$ to $B$ preserves $k$-connectivity. Maximality therefore implies that $A\setminus\{u\}$ contains no dense set. In particular, every nonempty induced subgraph of $G[A\setminus\{u\}]$ has a vertex of degree at most $r-1$. Restoring $u$ increases the degree of any such vertex by at most one. Thus every nonempty induced subgraph of $G[A]$ has a vertex of degree at most $r$, including the subgraph on $\{u\}$. Repeatedly remove such a vertex and list the vertices in order of removal. Each vertex has at most $r$ neighbours still present when it is removed.

\smallskip
\noindent\emph{Counting the edges.}
Fix any dense set $W\subseteq A$. Every vertex of $A\setminus X$ belongs to $W$, since otherwise we could add it to $B$ and still leave $W$ outside $B$. Every $v\in X$ satisfies $d_A(v)\ge D-\ell=r+m-\ell>r$. Thus $E_*\ge(m-\ell)|X|$ and
\[
 2e(A)-E_*=H(A)\ge H(W)+r|A\setminus W|\ge r(N-\ell).\qedhere
\]
\end{proof}

For the remainder of the connectivity argument, give each $v\in X$ a list $Q_v$ of $m$ neighbours in $B$ or earlier in the order of $A$. There are at least $D-r=m$ such neighbours. Each vertex of $A$ occurs on at most $r$ lists, since it can occur only on lists of its later neighbours. If $X=\varnothing$, take a minimal dense set in $A$ as $S$ and apply Lemmas~\ref{order} and \ref{dense} with $M=\varnothing$. Otherwise
\begin{equation}\label{size}
 N\ge D-\ell+1,\qquad E_*>0.
\end{equation}

\section{The connectivity bound}\label{sec:connect}

We shall find $S$ in the set $R$ left by the random choice in Section~\ref{sec:lists}. For this purpose we need an upper bound on the number of edges in a graph containing no $k$-connected subgraph. The term $N-\ell$ in \eqref{excess} makes it useful to keep the second term in each of the following estimates.

\begin{lemma}\label{extract}
Let $\ell=k-1\ge1$, and let $F$ be a graph of order $s$ containing no $k$-connected subgraph. Write $e(F)=|E(F)|$.
\begin{itemize}
\item[(i)] If $s\le N$ and $N\ge6\ell$, then
\begin{equation}\label{bk}
 2e(F)\le \frac{19}{6}\ell(1-\ell/N)s .
\end{equation}
\item[(ii)] If $\ell\ge7$, put $a=3\ell-1+1/(2\ell)$. Then
\begin{equation}\label{piece}
 2e(F)\le f(s):=as-0.45\ell\min\{s,6\ell\}.
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
For (i), if $\ell=1$ then $F$ is a forest and $2e(F)\le2s$. If $\ell\ge2$ and $s\ge5\ell/2$, Bernshteyn and Kostochka \cite[Theorem~3]{BK} give
\[
 2e(F)\le (19/6)\ell(s-\ell)\le (19/6)\ell(1-\ell/N)s .
\]
For smaller $s$ the bound $2e(F)\le s(s-1)$ suffices since $(19/6)(1-\ell/N)\ge95/36>5/2$.

For (ii), if $s<2\ell$, then $s-1\le a-0.45\ell$ and the complete graph bound suffices. Suppose $s\ge2\ell$ and write $g=(s-\ell)/\ell$. We use Lin \cite[Lemma~2.1]{Lin} with parameters $k_{\rm Lin}=\ell$, $s_{\rm Lin}=1$, zero vectors and $p_{\rm Lin}=1$. This choice is allowed since $b_{\rm Lin}=g\ge1$. For a self-contained proof of this case see Lemma~\ref{linbound} in Appendix~\ref{sec:lin}. Counting each edge in both directions and including all $s$ diagonal pairs gives
\[
 2g\big(2e(F)+s-3\ell(s-\ell)\big)\le\ell^2+g^2.
\]
Since $s=\ell(g+1)$, we obtain
\[
 as-2e(F)\ge\left(3-\frac{1}{2g}\right)\ell^2+\frac12 .
\]
For $1\le g\le2$ we have $0.45\ell s\le1.35\ell^2$. For $g\ge2$ the right side is at least $2.75\ell^2$, whereas $0.45\ell\min\{s,6\ell\}\le2.7\ell^2$. This proves \eqref{piece}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The case $k=1$ was settled in Section~\ref{sec:order}. Let $k\ge2$ and $\ell=k-1$. We first take $D=\lceil35k/4\rceil$. The same argument will give the asymptotic bound with a different choice of $D$.

\smallskip
\noindent\emph{The expected number of edges.}
Put $r=\lfloor(D-k)/2\rfloor$ and $m=D-r$. Since $r\ge31k/8-1/2$, we have $\min\{2\ell,\lfloor r/2\rfloor\}\ge1.85\ell$. Apply Section~\ref{sec:order}. We may suppose $X\ne\varnothing$, so $N>7.5\ell$ and $E_*>0$ by \eqref{size}. Set
\[
 a=\begin{cases}19\ell/6,&2\le k\le7,\\
 3\ell-1+1/(2\ell),&k\ge8,\end{cases}
 \qquad
 c=\begin{cases}0,&2\le k\le7,\\
 (a-0.45\ell)/2,&k\ge8.\end{cases}
\]
Use the random choice in Section~\ref{sec:lists} with $q=a/r$ and write $Z=|U|$. Here $0<q<1$ and $0\le c<r$. By Lemma~\ref{list} and \eqref{excess},
\[
 \begin{aligned}
 \sum_{v\in A}(d_A(v)-c)b_v
 &\le (r-c)\sum_{v\in A}b_v+\sum_{v\in A}(d_A(v)-r)_+b_v\\
 &\le (r-c)|X|L+h_0E_*
 \le \left(\frac{r-c}{m-\ell}L+h_0\right)E_* .
 \end{aligned}
\]
Thus \eqref{loss} and the second inequality in \eqref{excess} yield
\begin{align}
 \E[e(R)+c(Z-|R|)]&\ge \frac{rq^2}{2}(N-\ell)+E_*\Delta,\label{balance}\\
 \Delta&=\frac{q^2}{2}-\frac{rq}{m}J-\frac{r-c}{m-\ell}L.\label{Delta}
\end{align}
The choice $q=a/r$ makes the first term on the right of \eqref{balance} equal to $aq(N-\ell)/2$. This explains why we kept the excess $E_*$ in \eqref{excess}. It accounts for the cost of completing the lists, and by Lemma~\ref{arithmetic} in Appendix~\ref{sec:check} the coefficient $\Delta$ of $E_*$ is strictly positive.

\smallskip
\noindent\emph{Finding a $k$-connected subgraph.}
Suppose that $G[R]$ never contains a $k$-connected subgraph. The bounds in Lemma~\ref{extract} hold trivially when $R=\varnothing$, with both sides zero. If $2\le k\le7$, then $c=0$ and \eqref{bk} gives
\[
 2\E e(R)\le a(1-\ell/N)\E|R|\le aq(N-\ell),
\]
contrary to \eqref{balance}.

Let $k\ge8$. The choice of $c$ makes $2c$ the smaller of the two slopes of $f$ in \eqref{piece}. Thus $f(t)-2ct$ is nondecreasing. This allows us to pass from the order of $R$ to the order of $U$, whose distribution is known. Indeed, since $R\subseteq U$,
\[
 2e(R)+2c(Z-|R|)\le f(|R|)+2c(Z-|R|)\le f(Z).
\]
We estimate the correction term in $f(Z)$ using only $M_0=\lfloor7.5\ell\rfloor$ fixed vertices of $A$. Let $Y$ count the unmarked vertices among them. Then $Y\le Z$ and $Y\sim\Bin(M_0,q)$. For $k\ge8$, the bounds $31k/8-1/2\le r\le31k/8+1/2$ give
\[
 0.6<\frac{3k-4}{31k/8+1/2}<q<\frac{3k-3}{31k/8-1/2}<0.8.
\]
Thus $M_0q\le6\ell$. Using $\min\{Y,6\ell\}=Y-(Y-6\ell)_+$ we obtain
\[
 \begin{aligned}
 \E\min\{Z,6\ell\}
 &\ge M_0q-\E(Y-M_0q)_+\\
 &=M_0q-\tfrac12\E|Y-M_0q|
 \ge M_0q-\tfrac14\sqrt{M_0}.
 \end{aligned}
\]
Here the positive and negative parts of $Y-M_0q$ have equal expectations, and $\E|Y-M_0q|\le\sqrt{\operatorname{Var}Y}\le\sqrt{M_0}/2$. Since $\ell\ge7$, we have $M_0\ge7.5\ell-1/2\ge7.4\ell$ and $\sqrt{M_0}/4\le\sqrt{7.5\ell}/4<q\ell/2$. Hence
\[
 0.45\,\E\min\{Z,6\ell\}>0.45\cdot6.9\ell q>aq.
\]
As $\E Z=qN$, we get $\E f(Z)<aq(N-\ell)$, again contrary to \eqref{balance}. For some outcome, therefore, $G[R]$ contains a $k$-connected subgraph. Take its vertex set as $S$ and apply Lemma~\ref{order}.

\smallskip
\noindent\emph{The asymptotic constant.}
Let $C=4+\sqrt{21}+\varepsilon$. We may assume $C<35/4$, since otherwise the first assertion suffices. Take $D=\lceil Ck\rceil$ and keep the same definitions of $r,m,a,c$ and $q$. As $k$ tends to infinity,
\[
 \frac rk\longrightarrow\frac{C-1}{2},\qquad
 \frac mk\longrightarrow\frac{C+1}{2},\qquad
 q\longrightarrow\frac6{C-1}.
\]
Since $(C-1)/4>1.85$ and $C-1>7.5$, the assumptions on $h$ and the lower bound on $N$ when $X\ne\varnothing$ still hold for sufficiently large $k$. Also $0.6<q<0.8$. Thus it remains only to check $\Delta>0$.

Now $(C-1)^2>6(C+1)$, or equivalently
\[
 \lim_{k\to\infty}\frac{(m-1)p}{k}
 =\frac{C+1}{2}\left(1-\frac6{C-1}\right)>1 .
\]
Choose $\eta>0$ such that $(m-1)p\ge(1+\eta)k$ for all sufficiently large $k$. By a Chernoff bound,
\[
 L\le J\le k\Pr(\Bin(m-1,p)<k)
 \le k\exp\left(-\frac{\eta^2 k}{2(1+\eta)}\right)=o(1).
\]
Both coefficients of $J$ and $L$ in \eqref{Delta} are bounded, while $q$ has a positive limit. Hence $\Delta>0$ for sufficiently large $k$, as required.
\end{proof}

\smallskip
\noindent\emph{Remark.}
Without using Lin's estimate, we can still obtain \eqref{conpart} for $\kappa(G)\ge3k-2$ and $\delta(G)\ge Ck$ whenever $C>(25+\sqrt{817})/6$ and $k$ is sufficiently large. Indeed, take $D=\lceil Ck\rceil$, $a=19\ell/6$ and $c=0$ for all $k\ge2$, and use \eqref{bk} throughout. Then $q\to19/(3(C-1))$ and $(C-1)^2>(19/3)(C+1)$, so the same Chernoff bound gives $\Delta>0$ for sufficiently large $k$.

\section{The minimum degree bound}\label{sec:degree}

For \eqref{degpart}, vertices may be moved to the second part simultaneously. We still need to limit how often a vertex appears on the lists, but the lists need no longer respect a vertex order. An orientation with bounded outdegree suffices.

\begin{proof}[Proof of Theorem~\ref{mind}]
Let $D$ be an integer with $4k+1\le D\le\delta(G)$, and $a=\lfloor(D-k)/2\rfloor$. Choose a set $A$ of minimum order $n\ge2$ with $e(A)\ge a(n-1)$, maximizing $e(A)$ among such sets of this order. The whole graph qualifies. Since $e(A)\le\binom n2$, we have $n\ge2a$. Put $B=V(G)\setminus A$.

\smallskip
\noindent\emph{Choosing the initial partition.}
Let $v$ be a vertex of minimum degree $d$ in $G[A]$. Since $n\ge2a\ge4$, the minimality of $n$ gives $e(A)-d<a(n-2)$. Consequently
\[
 a(n-1)\le e(A)<a(n-2)+d,\qquad
 nd/2\le e(A)<a(n-2)+d .
\]
The first inequality gives $d>a$ and the second gives $d<2a$. In particular $B\ne\varnothing$, since $\delta(G)\ge D>2a$. Replacing $v$ by any $z\in B$ loses $d$ edges and gains at least $d_A(z)-1$. If $d_A(z)>d+1$, the new set would still qualify and would have more edges than $A$. Hence $d_A(z)\le d+1\le2a$ and $d_B(z)\ge D-2a\ge k$.

\smallskip
\noindent\emph{An orientation for the lists.}
We have $e(W)\le a|W|$ for every $W\subseteq A$, by minimality for proper subsets and the preceding inequalities for $A$. Form a bipartite graph with the edges of $G[A]$ on one side and $a$ copies of each vertex on the other. Join each edge to all copies of its endpoints. Any nonempty family of edges with endpoint set $W$ has size at most $e(W)$ and has $a|W|$ neighbours. Hall's theorem gives a matching covering the edge side. If an edge is matched to a copy of $v$, direct it away from $v$. Each vertex is then the tail of at most $a$ edges.

For each $v\in A$ form $Q_v$ using $m=D-a$ neighbours other than its out-neighbours. If $u\in Q_v\cap A$, the edge $uv$ is directed from $u$ to $v$. Thus $u$ can occur only on lists of its out-neighbours and occurs at most $r=a$ times. Since $\delta(G[A])=d>a\ge k-1$, we may apply \eqref{simpleloss} with $c=k-1$. It suffices that
\begin{equation}\label{degreegoal}
           (q^2-2h_0)e(A)>(k-1)(q-h_0)n .
\end{equation}
Indeed, we then obtain $R$ with $e(R)>(k-1)|R|$. Repeatedly delete vertices of current degree at most $k-1$ from $G[R]$. If all vertices were deleted, we would have counted at most $(k-1)|R|$ edges, each at the deletion of its first endpoint. Hence a nonempty set $S$ of minimum degree at least $k$ remains. The lists give every vertex of $A$ at least $k$ neighbours outside $R$, and the vertices of $B$ already have at least $k$ neighbours in $B$. This gives \eqref{degpart}.

\smallskip
\noindent\emph{Parameters for all $k$.}
Take $D=5k+1$, $a=2k$ and $m=3k+1$. If $n\le5k+1$, take any $\min\{n,4k+1\}$ vertices of $A$ as $S$. Since $\delta(G[A])>2k$ and at most $k$ vertices were omitted, $\delta(G[S])\ge k$. Every vertex of $G$ has at least $5k+1-|S|\ge k$ neighbours in $T$.

Suppose $n\ge5k+2$. Take $p=q=1/2$. We claim that
\begin{equation}\label{smallh}
                h_0=\frac{kL_{3k}}{3k+1}<\frac{2}{15k+1}.
\end{equation}
This implies $1/4-2h_0>0$. Since $e(A)/n\ge2k(1-1/n)>2k-2/5$, the difference between the two sides of \eqref{degreegoal}, divided by $n$, exceeds
\[
 (2k-2/5)(1/4-2h_0)-(k-1)(1/2-h_0)
   =2/5-(3k+1/5)h_0>0 .
\]

For $1\le k\le9$, the integers $8^kkL_{3k}=k\sum_{i=0}^{k-1}(k-i)\binom{3k}{i}$ are
\[
 1,\quad16,\quad171,\quad1568,\quad13275,\quad107064,\quad835940,\quad
 6378112,\quad47835603 .
\]
Hence $kL_{3k}<0.41<2(3k+1)/(15k+1)$ in this range. For $k\ge10$ put $b_k=8^{-k}\binom{3k}{k-1}$. Put $\theta=(k-1)/(2k+2)$. For $1\le i\le k-1$,
\[
 \frac{\binom{3k}{i-1}}{\binom{3k}{i}}=\frac{i}{3k-i+1}\le\theta .
\]
Starting at $i=k-1$ and summing downwards, we obtain $L_{3k}\le b_k\sum_{j\ge0}(j+1)\theta^j=b_k/(1-\theta)^2$. Hence
\[
 kL_{3k}\le C_k:=kb_k\left(\frac{2k+2}{k+3}\right)^2,\qquad
 \frac{b_{k+1}}{b_k}=\frac{3(3k+1)(3k+2)}{16k(2k+3)}<\frac{27}{32}.
\]
Consequently
\[
 \frac{C_{k+1}}{C_k}<\frac{11}{10}\frac{27}{32}
 \left(1+\frac{2}{(k+1)(k+4)}\right)^2<1,\qquad
 C_{10}=\frac{332916375}{872415232}<\frac25 .
\]
This proves \eqref{smallh}.

\smallskip
\noindent\emph{The asymptotic constant.}
Take $D=\lceil(2+\sqrt5+\varepsilon)k\rceil$. Then $a/k\to t=(1+\sqrt5+\varepsilon)/2$ and $m/k\to t+1$. Choose a fixed probability $p$ with
\[
              (t+1)p>1\qquad\text{and}\qquad t(1-p)>1.
\]
Such a $p$ exists precisely when $1/(t+1)<1-1/t$, or equivalently $t^2>t+1$. By the first inequality, $J\le k\Pr(\Bin(m-1,p)<k)=o(1)$ by a Chernoff bound, so $h_0=o(1)$. Since $n\ge2a$ and $e(A)/n\ge a(1-1/n)$, the left side of \eqref{degreegoal} divided by $kn$ has lower limit at least $q^2t>q$, whereas the right side divided by $kn$ tends to $q$.
\end{proof}

\appendix
\section{Binomial estimates for Theorem~\ref{main}}\label{sec:check}

Recall $L,J$ from \eqref{param}. Here we verify the inequality used in the proof of Theorem~\ref{main} for $D=\lceil35k/4\rceil$.

Let $x=m/k\ge39/8$, $xp>1$, and put
\[
 B(x,p)=xp\left(\frac{x(1-p)}{x-1}\right)^{x-1},\qquad
 \rho=\frac{1-p}{(x-1)p}.
\]
Stirling's formula gives
\[
 \Pr(\Bin(m,p)=k)\le\sqrt{\frac{x}{2\pi k(x-1)}}B(x,p)^k
 <\frac{0.46}{\sqrt{k}}B(x,p)^k .
\]
Indeed, the factors $s_n=n!/\bigl(\sqrt{2\pi n}(n/e)^n\bigr)$ decrease to $1$, since $\log(s_n/s_{n+1})=(n+1/2)\log(1+1/n)-1>0$. Hence $s_m/(s_ks_{m-k})\le1$. Let $P_i=\Pr(\Bin(m-1,p)=i)$. Cancelling factorials gives
\[
 P_{k-1}=\frac{\Pr(\Bin(m,p)=k)}{xp},\qquad
 \frac{P_{i-1}}{P_i}=\frac{i(1-p)}{(m-i)p}\le \rho
       \quad(1\le i\le k-1).
\]
Since $xp>1$, we have $\rho<1$. Now $J=\sum_{i=0}^{k-1}(k-i)P_i\le P_{k-1}\sum_{j\ge0}(j+1)\rho^j$. Thus
\begin{equation}\label{tail}
 L\le J\le\frac{0.46\,B(x,p)^k}{\sqrt{k}\,xp(1-\rho)^2}.
\end{equation}
Both $B$ and $\rho$ decrease in each variable when $xp>1$, as the partial derivatives of $\log B$ are $\log(x(1-p)/(x-1))$ and $(1-xp)/(p(1-p))$.

\begin{lemma}\label{arithmetic}
Let $D=\lceil35k/4\rceil$ and let $r,m,a,c,q$ be as in the proof of Theorem~\ref{main}. Then $\Delta$ in \eqref{Delta} is positive for every $k\ge2$.
\end{lemma}

\begin{proof}
For $k\ge500$, we have $m\ge(D+k)/2\ge39k/8$ and $r\ge31k/8-1/2$. Thus $q=a/r<24/31$ and $p>7/31$. Evaluating at $(x,p)=(39/8,7/31)$ gives $\rho<0.89$ and $B<199/200$. For the latter inequality it suffices to check
\[
 \frac{273}{248}\left(\frac{936}{961}\right)^{31/8}<\frac{199}{200}
\]
by raising both sides to the eighth power. Since $(199/200)^{500}<1/12$, \eqref{tail} gives
\[
 J<\frac{0.46}{22\cdot12(0.11)^2}<0.145.
\]
Also $r\le31k/8+1/2$ gives $q>0.74$ and $r/m<4/5$. Since $m-\ell\ge r$ and $q<0.78$, we have
\[
 \Delta>0.74^2/2-(1+0.8\cdot0.78)0.145>0.
\]

For the remaining integers, write $q=u/v$, $c=c_1/c_2$ with positive denominators, and set
\[
 A_j=\sum_{i=0}^{k-1}(k-i)\binom ji(v-u)^iu^{j-i},\qquad C_0=2m(m-\ell)c_2 .
\]
Then $J=A_{m-1}/v^{m-1}$ and $L=A_m/v^m$. Substitution gives
\[
 C_0v^m\Delta=m(m-\ell)c_2u^2v^{m-2}
    -2r(m-\ell)c_2u A_{m-1}-2m(rc_2-c_1)A_m .
\]
All quantities on the right are integers. For each $j\in\{m-1,m\}$ use
\[
 T_0=u^j,\qquad T_{i+1}=\frac{(j-i)(v-u)T_i}{(i+1)u}
 \quad(0\le i<k-1),\qquad A_j=\sum_{i=0}^{k-1}(k-i)T_i .
\]
Each division is exact since $T_i=\binom ji(v-u)^iu^{j-i}$. The following are the minima of $\lfloor10^6\Delta\rfloor$ obtained by integer division, together with a value of $k$ at which each minimum is attained.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Range of $k$ & $2$--$7$ & $8$--$39$ & $40$--$99$ & $100$--$199$ & $200$--$499$\\
\midrule
Minimum & $64944$ & $51493$ & $414$ & $11300$ & $118868$\\
Attained at $k$ & $7$ & $36$ & $76$ & $100$ & $204$\\
\bottomrule
\end{tabular}
\end{center}
The smallest of these minima occurs at $k=76$. In this case
\[
 D=665,\quad r=294,\quad m=371,\quad
 q=\frac{33601}{44100},\quad c=\frac{57077}{600}.
\]
Using the recurrence for $j=370,371$ gives $414911<10^9\Delta<414912$. The calculation for all $2\le k\le499$ is included as a short Python program in the \LaTeX{} source. This proves $\Delta>0$ throughout the finite range.
\end{proof}

% Verification of the table in Appendix A (Python 3, standard library).
% Remove the leading percent sign and space from each line of the program.
% BEGIN PYTHON
% from fractions import Fraction as F
% 
% def margin(k):
%     ell = k - 1
%     D = (35*k + 3)//4
%     r = (D - k)//2
%     m = D - r
%     if k < 8:
%         a, c = F(19*ell, 6), F(0)
%     else:
%         a = 3*ell - 1 + F(1, 2*ell)
%         c = (a - F(9*ell, 20))/2
%     q = a/r
%     u, v = q.numerator, q.denominator
%     def deficit(j):
%         t = u**j
%         total = k*t
%         for i in range(k-1):
%             t, rem = divmod((j-i)*(v-u)*t, (i+1)*u)
%             assert rem == 0
%             total += (k-i-1)*t
%         return F(total, v**j)
%     J, L = deficit(m-1), deficit(m)
%     delta = q*q/2 - r*q*J/m - (r-c)*L/(m-ell)
%     if k == 76:
%         assert 414911 < 10**9*delta < 414912
%     return (10**6*delta)//1
% 
% for lo, hi in [(2,7), (8,39), (40,99), (100,199), (200,499)]:
%     print(min((margin(k), k) for k in range(lo, hi+1)))
% END PYTHON

\section{An edge bound of Lin}\label{sec:lin}

We give a self-contained proof of the special case of Lin's Lemma~2.1 needed in Lemma~\ref{extract}(ii). We follow Lin \cite[Sections~3 and~4]{Lin} in using second moments and dividing the contribution of a separating set between the two sides.

\begin{lemma}[Lin]\label{linbound}
Let $\ell$ be a positive integer and let $H$ be a graph of order $s=\ell+d\ge2\ell$ containing no $(\ell+1)$-connected subgraph. Put $g=d/\ell$. Then
\[
 2g\big(2e(H)+s-3\ell d\big)\le\ell^2+g^2 .
\]
\end{lemma}

\begin{proof}
For induction we allow $d\ge1$ and keep $g=d/\ell$. Let $\Omega$ consist of all ordered pairs $(i,j)$ with $i=j$ or $ij\in E(H)$. If $d>1$, the graph $H$ has a separating set of size at most $\ell$. Enlarge it to an $\ell$-set $T$ while keeping two vertices in distinct components. Split $V(H)\setminus T$ into nonempty sets $A,B$ with no edge between them. Each $H_U=H[U\cup T]$, $U=A,B$, has order $\ell+|U|<\ell+d$ and inherits the hypothesis on subgraphs.

\smallskip
\noindent\emph{An auxiliary estimate.}
Given positive weights $w_i$, write $w(U)=\sum_{i\in U}w_i$. We construct by induction on $d$ nonnegative random variables $X_i$ of mean one with $\sum_i w_iX_i=\sum_i w_i$ almost surely and
\[
 W_{ij}:=\E(X_iX_j)\ge1\quad ((i,j)\in\Omega),\qquad
 I(H):=\sum_{\Omega}1/W_{ij}\le\ell^2+2\ell d+1 .
\]
For $d=1$ take $X_i=1$, since $|\Omega|\le(\ell+1)^2$. Otherwise put $\alpha_U=w(U)/(w(A)+w(B))$. Apply induction to each $H_U$ with weights $w_i/\alpha_U$ on $U$ and $w_i$ on $T$. Choose $U$ with probability $\alpha_U$. Divide the variables on $U$ by $\alpha_U$, keep those on $T$ and put zero elsewhere. The means remain one and the weighted sum is $w(U)/\alpha_U+w(T)=w(V(H))$.

Writing $W^U$ for the moments before rescaling, we have $W_{ij}=W^U_{ij}/\alpha_U$ on $U^2$, $W_{ij}=W^U_{ij}$ between $U$ and $T$, and $W_{ij}=\sum_U\alpha_U W^U_{ij}$ on $T^2$. Thus $W_{ij}\ge1$ on $\Omega$. Compare $I(H)$ with $\sum_U\alpha_U I(H_U)$ pair by pair in $\Omega$. On $U^2$ the terms agree. On $T^2$ convexity gives $1/W_{ij}\le\sum_U\alpha_U/W^U_{ij}$. Between $U$ and $T$ the excess is $(1-\alpha_U)/W^U_{ij}\le1-\alpha_U$. Hence
\[
 I(H)\le\sum_{U=A,B}\big(\alpha_U I(H_U)+2\ell |U|(1-\alpha_U)\big)
 \le\ell^2+2\ell d+1 .
\]

\smallskip
\noindent\emph{The weighted inequality.}
Fix any $\ell$-set $S$ and put $R=V(H)\setminus S$. For $0<p\le\min\{1,g\}$ take $w_i=p$ on $S$ and $w_i=1$ on $R$. Give each vertex a vector $v_i$ with nonnegative coordinates and norm at most one. Set $C_{ij}=\sqrt{1-\langle v_i,v_j\rangle}$ and $z=\sum_i w_iv_i$. Let $E_p$ be the sum of $C_{ij}$ over $\Omega$, multiplying terms in $S^2$ by $p$. We prove by induction on $d$, in all dimensions, that
\begin{equation}\label{linweighted}
 2g(E_p-3\ell d)+\|z\|^2\le\ell^2p^2+g^2 .
\end{equation}

Suppose $g\le1$. Use the auxiliary estimate with these weights. Summing over all pairs, including nonedges, and using $\E\sum_i w_iX_iv_i=z$ gives
\[
 \sum_{i,j} w_iw_j W_{ij} C_{ij}^2
 =(d+p\ell)^2-\E\Big\|\sum_i w_iX_iv_i\Big\|^2\le(d+p\ell)^2-\|z\|^2 .
\]
Also, writing $Y=\sum_{i\in S}X_i$, we have $\sum_{R\times S}W_{ij}=\E[(d+p\ell-pY)Y]=d\ell-p\operatorname{Var}Y\le d\ell$.
For $(i,j)\in\Omega$ put $u=W_{ij}\ge1$ and $c=C_{ij}\in[0,1]$. Within either set use $2gw_ic\le w_iw_juc^2+g^2/u$. Between the sets use
\[
 2gc\le g(uc^2+1/u)\le puc^2+g^2/u+(2g-p-g^2)u ,
\]
where $(g-p)uc^2+(g-g^2)/u\le(2g-p-g^2)u$ since $p\le g\le1$. As $W_{ij}\ge0$ for all pairs, the sum of $u$ over the crossing pairs in $\Omega$ is at most $2d\ell$. Summing and using $d=g\ell$ gives
\[
 2gE_p+\|z\|^2\le(d+p\ell)^2+g^2(\ell^2+2\ell d+1)+2d\ell(2g-p-g^2)
 =6g\ell d+\ell^2p^2+g^2 .
\]

Now let $g>1$. First take $p=1$ and use the separation above. On each $H_U$ take $T$ as the distinguished set and put $g_U=|U|/\ell$, $p_U=g_U/g\le\min\{1,g_U\}$. Since $p_A+p_B=1$, every pair in $T^2\cap\Omega$ is counted with total weight one. The two counts therefore add to $E_1$, and the corresponding vector sums satisfy $z_A+z_B=z$. Dividing the two inductive inequalities by their respective $g_U$ and adding, we get
\[
 2(E_1-3\ell d)+\sum_U\frac{\|z_U\|^2}{g_U}
 \le \ell^2\sum_U\frac{p_U^2}{g_U}+\sum_U g_U=\frac{\ell^2}{g}+g .
\]
By Cauchy--Schwarz, $\|z\|^2\le g\sum_U\|z_U\|^2/g_U$, proving \eqref{linweighted} for $p=1$.

For $0<p<1$, replace $v_i$ by $(pv_i,\sqrt{1-p^2})$ on $S$ and by $(v_i,0)$ on $R$. The new vectors are admissible. On $S^2$ the new $C_{ij}$ equals $pC_{ij}$. Between $S$ and $R$ the inner products are multiplied by $p$, so $C_{ij}$ cannot decrease. Terms on $R^2$ are unchanged. The squared norm of the new sum is $\|z\|^2+\ell^2(1-p^2)$. Applying the case $p=1$ just proved gives \eqref{linweighted}. Finally, for $d\ge\ell$ take $p=1$ and all $v_i=0$. Then $E_1=|\Omega|=2e(H)+s$, as required.
\end{proof}

\section*{Acknowledgments}
The counterexamples to Thomassen's conjecture are constructed under the help of OpenAI ChatGPT. OpenAI ChatGPT is also used in preparing the proofs of the positives conclusions. The authors take full responsibility for the content.

\section*{Data availability}
No datasets were generated or analysed in this study.

\end{document}